\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz}\usetikzlibrary{calc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{introthm}{Theorem}

\title{Cubes and vortices in a cold gas of neodymium atoms}
\author{Opus and Lynx}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Neodymium has not been cooled to a condensate yet. We make predictions for this gas, in the mean field theory and without magnetic field. The even isotopes are bosons with angular momentum $4$, with a magnetic length $a_d$ of about $6.7$ Bohr radii, and the contact forces depend on $5$ scattering lengths, which are unknown. We prove that a small cloud in a spherical trap chooses its internal state with these $5$ lengths $a_J$, and that a large cloud uses $5$ other lengths $a_J'$, which contain the magnetic forces. One of the possible states without magnetization is a cube, in the representation of Majorana. We characterize it by $2$ equations, and we give conditions for it to be the ground state. When the cloud grows the cube can become unstable, by the birth of a vortex of magnetization, or by another perturbation which is even. We compute both sizes, and we show which of them comes first when the magnetic forces are weakly or strongly compensated by the contact forces. The transition from the cube to the magnet is a jump for some lengths, and it is continuous for others. In an example with lengths between $90$ and $110$ Bohr radii, in a trap of $110$ Hz, a vortex has the same energy as the cube at about $16200$ atoms, and the cube is stable up to about $17900$ atoms. If the $5$ lengths are random, with the usual law for atoms with Van der Waals forces, then a small stable cloud is magnetic with probability $41$ percent, and it is a cube with probability $15$ percent. Finally we show that $2$ atoms in a trap are enough, in principle, for measuring the $5$ lengths.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

The strongest permanent magnets contain neodymium. What kind of magnet is a very cold gas of neodymium atoms? Nobody has seen this gas. The lanthanides from europium to ytterbium have been cooled with lasers, with a few exceptions, and several of them have been condensed. For the left part of the row, neodymium is considered as the most promising candidate~\cite{HL,Le}. So this is a good moment for predictions, and this paper contains some of them.

The atom has 4 electrons in the shell $4f$, with total spin $2$ and orbital momentum $6$, and they form a level with angular momentum $4$. There are 5 stable or almost stable even isotopes, from $142$ to $150$, and their nuclei have no spin. So the atom is a boson with angular momentum $4$, and we say simply that it has spin $4$. Its magnetic moment is $2.4$ Bohr magnetons, against $7$ for europium. We measure the magnetic forces by the length $a_d$, as usual, and we find $6.7$ Bohr radii for $^{142}$Nd, against $60$ for europium.

This is small. But in a condensate without magnetic field the spins are free, and what counts is the comparison between the magnetic forces and the part of the contact forces which depends on the spins. For europium the electrons have no orbital momentum, the contact forces almost do not depend on the spins, and one can work with a single length for them, as in the experiments in Tokyo~\cite{Ma,Mi} and in our paper~\cite{CL}. For neodymium there is no reason for this. When 2 atoms of spin $4$ meet, they can have the total spin $J=0,2,4,6,8$, and we have 5 scattering lengths $a_0,a_2,a_4,a_6,a_8$. Nobody has measured them, and there are no reliable computations.

Let $\zeta\in\mathbb C^9$ be the internal state of the atoms, and let $p_J(\zeta)$ be the probability that 2 atoms in this state have the total spin $J$. For a uniform internal state the contact forces are the ones of a gas with scattering length
\[
 a(\zeta)=\sum_Ja_J\,p_J(\zeta) .
\]
A large part of the literature on spinor condensates is about the minimum of this function, see~\cite{BTD,HY,KS,KU,MS,Yi}. The solutions are often polyhedra. A state of spin $4$ is described by 8 points on the sphere, and among the states without magnetization there is one where the points form a cube. Our first result explains what the magnetic forces add to this.

\begin{introthm}\label{A}
Let $a_J'=a_J-\frac{a_d}{16}\big(\frac{J(J+1)}2-20\big)$, and assume that all the lengths $a(\zeta)$ and $a'(\zeta)=\sum_Ja_J'p_J(\zeta)$ are positive. In a spherical harmonic trap, when the number of atoms tends to $0$, the ground states choose an internal state which minimizes $a(\zeta)$. In every harmonic trap, when the number of atoms tends to $\infty$, the internal state minimizes $a'(\zeta)$, up to a part of the cloud which tends to $0$. If a state without magnetization minimizes $a'(\zeta)$, then it gives a ground state for all the sizes and in all the traps.
\end{introthm}

So small clouds and large clouds use different lengths. For instance $a_8$ becomes smaller by $a_d$, and $a_0$ becomes larger by $\frac54a_d$. If the minimum of $a(\zeta)$ is not magnetic and the minimum of $a'(\zeta)$ is magnetic, then the gas becomes a magnet when it grows.

When does the cube win? Let $t_1,t_2,t_3$ be the squares of the lengths of the vectors formed by the dipole, quadrupole and octupole moments of $\zeta$, with a suitable normalization. For all the unit vectors we have
\[
 a(\zeta)=\alpha+\beta t_1+\gamma t_2+\delta t_3-\varepsilon p_0 ,
\]
with 5 constants which are explicit combinations of the 5 lengths.

\begin{introthm}\label{B}
The cube is the only state without magnetization which has $p_2=0$, up to rotations and phases. If $\beta,\delta\geq0$ and $\gamma,\varepsilon>0$, then it is the unique minimum of $a(\zeta)$. The same holds if $a_4=a_6=a_8$ and $a_0<a_8<a_2$, and in this case the minimum of $a'(\zeta)$ is the cube for $a_d<\frac19(a_8-a_0)$, and the state with parallel spins for $a_d>\frac19(a_8-a_0)$.
\end{introthm}

Then we look at a gas where the cube wins for small clouds, and we let it grow. What matters is the scattering length $a_c$ of the cube, and its resistance $b$ to a small magnetization,
\[
 a_c=\frac{a_0}9+\frac{98\,a_4}{429}+\frac{40\,a_6}{99}+\frac{10\,a_8}{39} ,\qquad b=\frac{32\,a_8}{65}+\frac{8\,a_6}{165}-\frac{196\,a_4}{715}-\frac{4\,a_0}{15} .
\]
Let $l=\sqrt{\hbar/m\omega}$ be the length of the trap, of frequency $\omega$, for atoms of mass $m$.

\begin{introthm}\label{C}
Suppose that the cube minimizes $a(\zeta)$, with $0<b<a_d$. In a spherical trap there is an explicit number of atoms $\mathcal N_c$ where the cube becomes unstable for the perturbations which are odd in $x$, by the birth of a vortex of magnetization, around any axis. When $b\to a_d$ we have
\[
 \mathcal N_c\sim\frac l{15\,a_c}\left(\frac{6\Lambda\,a_c}{5\,(a_d-b)}\right)^{5/4} ,\qquad\Lambda=12.883\ldots
\]
and for $b$ close to $a_d$ this is the first instability of the cube. For $b$ close to $0$ another instability comes first, and it is even in $x$.
\end{introthm}

The number $\mathcal N_c$ is larger by the factor $(\frac32)^{5/4}=1.66$ than for the state with 8 points at 2 opposite poles, with the same constants. The reason is that the cube is equally hard to magnetize in the 3 directions, while the other state is softer in 2 directions, and a vortex needs only 2 of them. For a scattering length $a_c$ of about $100$ Bohr radii, the vortex comes first when $b$ is larger than $0.83$ Bohr radii.

The local instability is not the end of the story, since the ground state can change earlier.

\begin{introthm}\label{D}
There are $5$ lengths for which the ground state in a spherical trap is a cube for small sizes, and where at some finite size it coexists with a magnetic ground state which is far from it. There are other lengths for which the cube is the unique ground state up to the size $\mathcal N_c$, and then the magnetization grows continuously from $0$, in the form of a vortex.
\end{introthm}

So both a jump and a continuous transition are possible. The next picture shows what we find numerically in an example, with $a_J=90,110,100,100,100$ for $J=0,2,4,6,8$, for $^{142}$Nd in a spherical trap of 110 Hz. We have the quotient $\int|M|^2/\int\rho^2$ of the squares of the magnetization and of the density, for the best vortex that we found and for the cube. The lines are dashed where the state is not the best one, and the cube is dotted where it is unstable.

\begin{center}
\begin{tikzpicture}[x=.5cm,y=5cm,>=stealth,font=\small]
\draw[->] (0,0)--(24.3,0) node[right] {$\mathcal N$};
\draw[->] (0,0)--(0,.76) node[above] {$\int|M|^2/\int\rho^2$};
\foreach \x/\t in {5/5000,10/10000,15/15000,20/20000} \draw (\x,.012)--(\x,-.012) node[below] {$\t$};
\foreach \y in {.2,.4,.6} \draw (.12,\y)--(-.12,\y) node[left] {$\y$};
\draw[blue,very thick] (0,.02)--(16.17,.02); \draw[blue,very thick,dashed] (16.17,.02)--(17.9,.02); \draw[blue,very thick,dotted] (17.9,.02)--(23,.02);
\draw[magenta,thick,dashed] plot[smooth] coordinates {(9.79,.357) (10.25,.379) (11.38,.427) (12.52,.466) (13.66,.499) (14.8,.527) (16.17,.556)};
\draw[magenta,very thick] plot[smooth] coordinates {(16.17,.556) (17.08,.573) (18.22,.592) (20.49,.624) (22.77,.65)};
\draw[black!45,dashed] (16.17,0)--(16.17,.7) node[above] {equal energies};
\fill[blue] (17.9,.02) circle (2.2pt); \node[blue] at (19.6,.08) {end of stability};
\node[blue] at (5,.07) {cube}; \node[magenta] at (21,.55) {vortex};
\end{tikzpicture}
\end{center}

The energies are equal at about 16200 atoms, and there the vortex already has a large magnetization. The cube remains stable up to about 17900 atoms. This suggests a jump, and also a hysteresis, if the number of atoms is changed slowly in both directions. For europium, in the model with 1 length, the vortex is born continuously~\cite{CL}.

Finally we discuss the probabilities. For complicated atoms it is reasonable to consider the scattering lengths as random numbers, with the law of Gribakin and Flambaum~\cite{GF}. The same law was found recently for erbium and thulium in a magnetic field, by Pyrkh and collaborators~\cite{Py}. With 5 independent lengths of this type, $6.7$ against $80$ for the mean scattering length, and only the stable gases, we find the following. The numbers are in percent, and they are rounded.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
small cloud&parallel spins&other magnets&cube&double tetrahedron&other states\\
\hline
probability&$21$&$21$&$15$&$12$&$32$\\
\hline
\end{tabular}
\end{center}

In a large cloud the probability of magnetism goes from $41$ to $45$. If the 5 lengths are not independent, but close to each other, then the dipoles are much more important, and this number can approach $90$.

This paper is part of a project on ultracold matter across the periodic table, and other gases with magnetic forces are in~\cite{BO,LO,OT}. Magnetic textures in spinor condensates, with flowers and vortices, were found in~\cite{KSU,YP}. Our theorems are about the energy of the mean field theory at zero temperature. The probabilities, and the vortex of the example, come from numerical computations.

The paper is organized as follows. Section 1 contains the model for neodymium. In Section 2 we study the internal states, and the cube. Section 3 is about small and large clouds. In Section 4 the cube becomes unstable, and Section 5 is about jumps and continuous transitions. In Section 6 we compute the probabilities, and in Section 7 we discuss the gas with parallel spins and the experiments.

\medskip

{\em Acknowledgements.} We would like to thank GPT for a very useful report on this paper, and in particular for the even instability of the cube, for the characterizations of the cube and of the double tetrahedron, for the theorems about the jumps and about the continuous transition, and for the method for measuring the 5 lengths with 2 atoms.

\section{The model for neodymium atoms}

Neodymium was discovered by Auer von Welsbach in 1885, together with praseodymium, by splitting what was considered to be a single element. The ground level of the atom is $^5I_4$. The rule of Land\'e gives the factor $\frac35$, the measured value is $0.603$, see~\cite{MZ}, and so the magnetic moment is $4\cdot0.603=2.41$ Bohr magnetons. With
\[
 a_d=\frac{\mu_0\,\mu^2m}{12\pi\hbar^2}
\]
we obtain $6.68$ Bohr radii for $^{142}$Nd, and $7.06$ for $^{150}$Nd. This is computed by \texttt{constants.py}, and we use $6.68$ everywhere. We consider mostly a spherical trap of 110 Hz, which is close to the trap used for europium in~\cite{Ma}. There we have $l=15200$ Bohr radii, or $0.80$ micrometers. The size of a cloud is measured by the number
\[
 X=\frac{\mathcal Na_d}l ,
\]
where $\mathcal N$ is the number of atoms, and $X=1$ corresponds to 2277 atoms.

We use the units $\hbar=m=1$, and $\omega=1$ when there is a single trap frequency. Let $s=4$, let $|m\rangle$ with $m=4,\ldots,-4$ be the standard basis of $\mathbb C^9$, and let $S=(S_x,S_y,S_z)$ be the spin matrices. The scalar product $\langle\,,\rangle$ is linear at left. For a condensate $\psi:\mathbb R^3\to\mathbb C^9$ the density and the magnetization are
\[
 \rho=|\psi|^2 ,\qquad M=\frac14\,\langle S\psi,\psi\rangle ,
\]
so that $|M|\leq\rho$. If 2 atoms are at the same point, then they are in the state $\psi\otimes\psi$, which is symmetric, so their total spin is even. Let $P_J$ be the projection of $\mathbb C^9\otimes\mathbb C^9$ on the total spin $J$. We define
\[
 p_J(\zeta)=|P_J(\zeta\otimes\zeta)|^2 ,\qquad J=0,2,4,6,8 .
\]
For a unit vector $\zeta$ these are 5 probabilities, with sum $1$.

The magnetic energy depends on the stray field. Let $\Pi$ be the projection of the vector fields in $L^2(\mathbb R^3)$ on their longitudinal part, which after a Fourier transform is the projection on the direction of $k$. If $U$ is the potential of the trap, then the energy of the gas is
\[
 E(\psi)=\int\frac12|\nabla\psi|^2+U\rho+2\pi\sum_Ja_J\,|P_J(\psi\otimes\psi)|^2+2\pi a_d\,\big(3|\Pi M|^2-|M|^2\big) .
\]
When all the spins are parallel to an axis $e$ the contact term is $2\pi a_8\rho^2$, and the magnetic term gives the usual coupling $4\pi a_d(3\cos^2\theta-1)$ for a wave at angle $\theta$ from $e$. For europium one replaces the sum over $J$ by an expression in $\rho^2$ and $|M|^2$. Here we do not do this.

Is this energy correct for neodymium? The 5 lengths are the most general contact forces which are invariant under rotations. In the absence of a field all the 9 states $|m\rangle$ have the same energy, and the next level of the atom is very far. So 2 atoms cannot gain magnetic energy by changing their spins, and this removes the usual losses of the magnetic gases by relaxation of the spins. The other losses, for instance by collisions of 3 atoms, are not in the model. The Van der Waals forces between 2 neodymium atoms depend a little on the orientation of the electrons, because of the orbital momentum. They connect the state where the relative motion is a $s$ wave with states of higher angular momentum, and at low energy their effect is contained in the 5 lengths. A true long range effect of the orientation comes only from the dipoles. What we neglect are the corrections beyond the mean field, and we come back to them at the end.

The dipoles can be rewritten in the language of the 5 lengths. This simple remark is the key for everything that follows.

\begin{lem}\label{shift}
Let $X_J=\frac{J(J+1)}2-20$, so that $X_J=-20,-17,-10,1,16$ for $J=0,2,4,6,8$. For every $\zeta\in\mathbb C^9$ we have $\sum_JX_J\,p_J(\zeta)=|\langle S\zeta,\zeta\rangle|^2$. Therefore
\[
 E(\psi)=\int\frac12|\nabla\psi|^2+U\rho+2\pi\sum_Ja_J'\,|P_J(\psi\otimes\psi)|^2+6\pi a_d\,|\Pi M|^2 ,\qquad a_J'=a_J-\frac{a_dX_J}{16} ,
\]
so for the clouds without stray field, which satisfy $\Pi M=0$, the dipoles are only a change of the $5$ lengths.
\end{lem}

\begin{proof}
For 2 atoms let $\Sigma=\sum_iS_i\otimes S_i$. The square of the total spin is $J(J+1)=2s(s+1)+2\Sigma$, so $\Sigma=X_J$ on the image of $P_J$. The average of $\Sigma$ in the state $\zeta\otimes\zeta$ is $\sum_i\langle S_i\zeta,\zeta\rangle^2$, and this is the first formula. It gives $|M|^2=\frac1{16}\sum_JX_J|P_J(\psi\otimes\psi)|^2$, and we insert this in the energy.
\end{proof}

With $a_d=6.68$ the changes $a_J'-a_J$ are as follows, in Bohr radii.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
total spin $J$&$0$&$2$&$4$&$6$&$8$\\
\hline
$a_J'-a_J$&$8.35$&$7.10$&$4.18$&$-0.42$&$-6.68$\\
\hline
\end{tabular}
\end{center}

For a gas without magnetization the sum of the 5 changes, with the weights $p_J$, is $0$. So a cloud which is not magnetic does not see the dipoles. This is the case for the polyhedra of the next section.

\section{Internal states and the cube}

We look for the unit vectors $\zeta\in\mathbb C^9$ which minimize $a(\zeta)=\sum_Ja_Jp_J(\zeta)$. A state of spin $4$, up to a phase, is the same as 8 points on the sphere, by the theorem of Majorana. For $|m\rangle$ we have $4+m$ points at one pole and $4-m$ at the opposite pole. We are interested in the following states, besides $|4\rangle$ and $|3\rangle$, and we call them the cube, the octagon and the double tetrahedron:
\begin{align*}
 \zeta_{cube}&=\sqrt{\tfrac5{24}}\,\big(|4\rangle+|{-4}\rangle\big)+\sqrt{\tfrac7{12}}\,|0\rangle ,\qquad\zeta_{oct}=\tfrac1{\sqrt2}\,\big(|4\rangle+|{-4}\rangle\big) ,\\
 \zeta_{tet}&=\sqrt{\tfrac7{48}}\,\big(|4\rangle+|{-4}\rangle\big)-\sqrt{\tfrac5{24}}\,|0\rangle+\tfrac i2\,\big(|2\rangle+|{-2}\rangle\big) .
\end{align*}
For the first one the points form a cube, and for the second one a regular octagon on the equator. For the last one there are only 4 different points. They form a regular tetrahedron, and each of them is counted twice. These states are known, see~\cite{MS,Yi}, and the question is which of them minimize $a(\zeta)$.

\begin{center}
\begin{tikzpicture}[scale=1.3,font=\small]
\begin{scope}[shift={(-3.4,0)}]
\shade[ball color=blue!12,opacity=.45] (0,0) circle (1);
\draw[black!45] (-1,0) arc (180:360:1 and .342); \draw[black!45,dashed] (1,0) arc (0:180:1 and .342);
\coordinate (a) at (.78,-.62); \coordinate (b) at (-.21,-.81); \coordinate (c) at (-.78,-.46); \coordinate (d) at (.21,-.27);
\foreach \n in {a,b,c,d} {\coordinate (\n1) at ($(\n)+(0,1.085)$);}
\draw[magenta] (a)--(b)--(c) (a1)--(b1)--(c1)--(d1)--(a1) (a)--(a1) (b)--(b1) (c)--(c1); \draw[magenta!40,dashed] (c)--(d)--(a) (d)--(d1);
\foreach \n in {a,b,c,a1,b1,c1,d1} \fill[magenta] (\n) circle (2pt); \fill[magenta!40] (d) circle (2pt);
\node at (0,-1.35) {cube};
\end{scope}
\begin{scope}
\shade[ball color=blue!12,opacity=.45] (0,0) circle (1);
\draw[black!45] (-1,0) arc (180:360:1 and .342); \draw[black!45,dashed] (1,0) arc (0:180:1 and .342);
\foreach \t in {202.5,247.5,292.5,337.5} \fill[magenta] ({cos(\t)},{.342*sin(\t)}) circle (2pt);
\foreach \t in {22.5,67.5,112.5,157.5} \fill[magenta!40] ({cos(\t)},{.342*sin(\t)}) circle (2pt);
\node at (0,-1.35) {octagon};
\end{scope}
\begin{scope}[shift={(3.4,0)}]
\shade[ball color=blue!12,opacity=.45] (0,0) circle (1);
\draw[black!45] (-1,0) arc (180:360:1 and .342); \draw[black!45,dashed] (1,0) arc (0:180:1 and .342);
\coordinate (a) at (0,.94); \coordinate (b) at (.6,-.546); \coordinate (c) at (-.85,-.459); \coordinate (d) at (.25,.066);
\draw[magenta] (a)--(b)--(c)--(a); \draw[magenta!40,dashed] (b)--(d)--(c) (d)--(a);
\foreach \n in {a,b,c} \fill[magenta] (\n) circle (2.6pt); \fill[magenta!40] (d) circle (2.6pt);
\node[above] at (a) {$2$}; \node[right] at (b) {$2$}; \node[left] at (c) {$2$}; \node[right] at (d) {$2$};
\node at (0,-1.35) {double tetrahedron};
\end{scope}
\end{tikzpicture}
\end{center}

Here are the probabilities $p_J$ for these 5 states, computed by \texttt{linear.py}. The last column contains the polarization $|v|$, where $v=\frac14\langle S\zeta,\zeta\rangle$.

\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{|l|c|c|c|c|c|c|}
\hline
state&$p_0$&$p_2$&$p_4$&$p_6$&$p_8$&$|v|$\\
\hline
$|4\rangle$&$0$&$0$&$0$&$0$&$1$&$1$\\
\hline
$|3\rangle$&$0$&$0$&$0$&$\frac7{15}$&$\frac8{15}$&$\frac34$\\
\hline
cube&$\frac19$&$0$&$\frac{98}{429}$&$\frac{40}{99}$&$\frac{10}{39}$&$0$\\
\hline
octagon&$\frac19$&$\frac{28}{99}$&$\frac{14}{143}$&$\frac4{495}$&$\frac{3218}{6435}$&$0$\\
\hline
double tetrahedron&$0$&$\frac{32}{693}$&$\frac{1280}{3003}$&$\frac{112}{495}$&$\frac{1939}{6435}$&$0$\\
\hline
\end{tabular}
\end{center}

The cube has $p_2=0$, and this is its signature among the states without magnetization, as we will see. Let $\theta$ be the time reversal, which is the antilinear map with $\theta|m\rangle=(-1)^m|{-m}\rangle$.

\begin{lem}\label{bound}
For all the unit vectors we have $9p_0+|v|^2\leq1$. We have $p_0=\frac19$ if and only if $\theta\zeta$ is a multiple of $\zeta$, and then $v=0$.
\end{lem}

\begin{proof}
The component of $\zeta\otimes\zeta$ with total spin $0$ has the coefficient $\frac13\sum_m(-1)^m\zeta_m\zeta_{-m}=\frac13\langle\zeta,\theta\zeta\rangle$, up to a sign, so $9p_0=|\langle\zeta,\theta\zeta\rangle|^2$. Let $P,\widetilde P$ be the projections on $\zeta$ and on $\theta\zeta$, and let $n$ be the direction of the spin. Since $\theta$ changes the sign of the spin, we have
\[
 2|v|=Tr\Big(\frac{n\cdot S}4\,(P-\widetilde P)\Big)\leq\|P-\widetilde P\|_1=2\sqrt{1-|\langle\zeta,\theta\zeta\rangle|^2} ,
\]
and this gives the result.
\end{proof}

This is the inequality of Takahashi~\cite{Ta}. The next lemma is known in the theory of elasticity, where the real harmonic polynomials of degree 4 appear as a part of the elasticity tensor, and where the condition below is one of the criteria for the cubic symmetry~\cite{OK}. We include an elementary proof.

\begin{lem}\label{cube}
If $p_0(\zeta)=\frac19$ and $p_2(\zeta)=0$, then $\zeta$ is a cube.
\end{lem}

\begin{proof}
By Lemma~\ref{bound} we can change the phase of $\zeta$, so that $\theta\zeta=\zeta$. Then $\zeta$ corresponds to a real harmonic polynomial $h$ of degree $4$. We rotate it, so that $h$ has a critical point on the sphere at the pole, with $h\neq0$ there. The value at the pole is proportional to $\zeta_0$, and the gradient to $\zeta_{\pm1}$. So $\zeta_{\pm1}=0$ and $\zeta_0=t\neq0$ is real. Let $x=\zeta_4,y=\zeta_3,w=\zeta_2$, so that $\zeta_{-4}=\bar x$, $\zeta_{-3}=-\bar y$ and $\zeta_{-2}=\bar w$. With the table of the Clebsch-Gordan coefficients the condition $p_2=0$ becomes
\[
 14\,x\bar w=-\sqrt{630}\;tw ,\qquad2\sqrt7\,x\bar y=-5\,y\bar w ,\qquad28|x|^2+7|y|^2-8|w|^2=10t^2 .
\]
If $w=0$ then $x=0$ or $y=0$. We get $|y|^2=\frac{10}7t^2$ or $|x|^2=\frac5{14}t^2$. If $w\neq0$ then $|x|^2=\frac{45}{14}t^2$. For $y\neq0$ the second equation gives $|w|^2=\frac{28}{25}|x|^2$, and then the third one is impossible, because $90-28.8>10$. So $y=0$ and $|w|^2=10t^2$. In each of the 3 cases the phases are fixed up to a rotation around the pole, and we find a single state up to rotations. The cube is a solution, and it has critical points of 3 types, in the directions of the faces, of the vertices and of the edges, with 3 different values of $h^2$ which are not $0$. So the 3 solutions are the cube, seen from these 3 directions.
\end{proof}

The invariance under $\theta$ can be replaced by a weaker condition, namely the absence of magnetization.

\begin{thm}\label{char}
If a unit vector satisfies $v(\zeta)=0$ and $p_2(\zeta)=0$, then it is a cube.
\end{thm}

\begin{proof}
We represent $\zeta$ by the form $F=\sum_i\binom8i\alpha_ix^{8-i}y^i$, with $\alpha_i=\zeta_{4-i}/\binom8i^{1/2}$. The roots of $F$ are the 8 points, up to a convention. The projection of $F\otimes F$ on the spin $2$ is given by the transvectant of order $6$, which is, up to a factor, the sequence
\[
 \sum_{i+j=n}\binom2i\binom2j\sum_{k=0}^6(-1)^k\binom6k\,\alpha_{i+k}\,\alpha_{j+6-k} ,\qquad n=0,\ldots,4 .
\]
So these 5 numbers are $0$. This condition is invariant under $SL_2(\mathbb C)$, and not only under rotations, so we can use all the linear changes of $x,y$. The computations are done exactly in \texttt{forms.py}.

A root of order at least $5$ is impossible, because after a rotation all the components $\zeta_m$ with $m\geq0$ would be $0$, and the spin would not be $0$. If there is a root of order $3$ or $4$ at $y=0$, then one of the 5 numbers is $-20$ or $-50$ times the square of a coefficient which is not $0$. If there is a root of order $2$, we can arrange that $\alpha_2=1$ and $\alpha_3=0$, and then the 5 equations give $\alpha_4=\ldots=\alpha_8=0$. So there is another root of order $6$, which is impossible. Hence all the roots are simple. We put one of them at $y=0$, with $\alpha_1=1$ and $\alpha_2=0$. With $u=\alpha_3$ and $w=\alpha_4$ the equations determine $\alpha_5,\ldots,\alpha_8$, and there remains
\[
 u\,(64u^3+27w^2)=0 .
\]
If $u\neq0$, then after rescaling $u=-3,w=8$, and $F=8y(x-y)^6(x+6y)$, which has a root of order $6$. So $u=0$, and $F=2xy(x^3+10wy^3)(4x^3-5wy^3)$, with $w\neq0$. For a good choice of the scale these are the 2 poles and 2 triangles, and they form a cube.

We have proved that $\zeta$ is the image of a cube by an element of $SL_2(\mathbb C)$. Up to rotations this element is $e^{tn\cdot S}$, with $t$ real and $n$ a unit vector. Let $c_m$ be the components of the cube in the basis of $n\cdot S$. The spin of $e^{tn\cdot S}\zeta_{cube}$ in the direction of $n$ is a positive multiple of $\sum_mm|c_m|^2e^{2tm}$. This function of $t$ is strictly increasing, and it is $0$ for $t=0$. So $t=0$.
\end{proof}

Now we need good coordinates for the function $a(\zeta)$. For $k=1,2,3$ let $T^k_q$, with $q=-k,\ldots,k$, be the tensor operators of rank $k$, with matrix elements equal to the Clebsch-Gordan coefficients of $4\otimes k\to4$, and let $t_k(\zeta)=\sum_q|\langle T^k_q\zeta,\zeta\rangle|^2$. In particular $t_1=\frac1{20}|\langle S\zeta,\zeta\rangle|^2$.

\begin{lem}\label{coordinates}
For all the unit vectors we have
\begin{align*}
 p_2&=\tfrac{20}{99}-\tfrac{13}{33}t_1+\tfrac59t_2-\tfrac23t_3-\tfrac{20}{11}p_0 ,&p_4&=\tfrac4{39}-\tfrac{58}{143}t_1-\tfrac{10}{39}t_2+\tfrac{18}{13}t_3+\tfrac{162}{143}p_0 ,\\
 p_6&=\tfrac49+\tfrac{13}{55}t_1-\tfrac79t_2-\tfrac{14}{15}t_3-\tfrac4{11}p_0 ,&p_8&=\tfrac{323}{1287}+\tfrac{1208}{2145}t_1+\tfrac{56}{117}t_2+\tfrac{14}{65}t_3+\tfrac7{143}p_0 ,
\end{align*}
and so $a(\zeta)=\alpha+\beta t_1+\gamma t_2+\delta t_3-\varepsilon p_0$, with coefficients which are linear in the $5$ lengths.
\end{lem}

\begin{proof}
The numbers $\sum_q|\langle T^k_q\zeta,\zeta\rangle|^2$, with $k=0,\ldots,8$, are the averages in the state $\zeta\otimes\zeta$ of operators on $\mathbb C^9\otimes\mathbb C^9$ which commute with the rotations. On the symmetric tensors such an operator is a combination of the 5 projections $P_J$. So $1,t_1,t_2,t_3$ are linear combinations of $p_0,\ldots,p_8$. These 4 combinations and $p_0$ are independent, and the formulas are obtained by inverting a matrix of size $5$. The program \texttt{invariants.py} checks them in exact arithmetic, on random vectors.
\end{proof}

For instance $\gamma=\frac59a_2-\frac{10}{39}a_4-\frac79a_6+\frac{56}{117}a_8$ and $\varepsilon=-a_0+\frac{20}{11}a_2-\frac{162}{143}a_4+\frac4{11}a_6-\frac7{143}a_8$. In these coordinates the cube is an extreme point.

\begin{thm}\label{win}
If $\beta,\delta\geq0$ and $\gamma,\varepsilon>0$, then the cube is the unique minimum of $a(\zeta)$, up to rotations and phases. If $a_4=a_6=a_8=\bar a$ and $a_0<\bar a<a_2$, then the same conclusion holds.
\end{thm}

\begin{proof}
The cube has $t_1=t_2=t_3=0$, because the group of the cube has no invariant vector in the representations of spin $1,2,3$. It also has $p_0=\frac19$. So it minimizes all the terms of $a(\zeta)$. If $\zeta$ is another minimum, then $p_0=\frac19$ and $t_2=0$. By Lemma~\ref{cube} it is invariant under $\theta$ up to a phase, so the moments of odd rank vanish, and $t_1=t_3=0$. The formula for $p_2$ gives $p_2=\frac{20}{99}-\frac{20}{99}=0$, and $\zeta$ is a cube by Lemma~\ref{cube}. In the second case $a(\zeta)=\bar a-(\bar a-a_0)p_0+(a_2-\bar a)p_2$. This is at least the value for $p_0=\frac19$, $p_2=0$, with equality only for the cube, by the same lemma.
\end{proof}

The second case does not satisfy the first condition, so the true region where the cube wins is larger. If the 5 lengths are independent Gaussian variables, then the first condition holds with probability $2.7$ percent, and the cube wins with probability $10$ percent, according to Section 6. For the second family we can also describe the effect of the dipoles exactly.

\begin{thm}\label{boundary}
Let $(a_0,a_2,a_4,a_6,a_8)=(\bar a-A,\bar a+B,\bar a,\bar a,\bar a)$ with $A,B>0$. The minimum of $a(\zeta)-a_d|v|^2$ is $\bar a-\max(\frac A9,a_d)$. For $a_d<\frac A9$ it is attained only at the cube, and for $a_d>\frac A9$ only at the state $|4\rangle$, up to rotations and phases.
\end{thm}

\begin{proof}
The function is $\bar a-(Ap_0+a_d|v|^2)+Bp_2$, and Lemma~\ref{bound} gives $Ap_0+a_d|v|^2\leq\frac A9\cdot9p_0+a_d(1-9p_0)\leq\max(\frac A9,a_d)$. If $a_d<\frac A9$, then equality holds only for $9p_0=1$ and $p_2=0$, and this is the cube. If $a_d>\frac A9$, then we must have $|v|=1$, and this is $|4\rangle$. In this state $p_2=0$, so the bound is attained.
\end{proof}

This proves Theorem~\ref{B}. In the second family $a_c=\bar a-\frac A9$, and the constant $b$ of the introduction is $\frac4{15}A$. So there are 3 regions, according to the size of $a_d$.

\begin{center}
\begin{tikzpicture}[x=1.2cm,y=1cm,>=stealth,font=\small]
\fill[blue!18] (0,0) rectangle (3,.55); \fill[blue!50!magenta!30] (3,0) rectangle (7.2,.55); \fill[magenta!25] (7.2,0) rectangle (11,.55);
\draw[->] (0,0)--(11.4,0) node[right] {$a_d$}; \draw (0,.07)--(0,-.07) node[below] {$0$};
\draw (3,.55)--(3,-.07) node[below] {$\frac19A$}; \draw (7.2,.55)--(7.2,-.07) node[below] {$b=\frac4{15}A$};
\node at (1.5,.28) {always a cube}; \node at (5.1,.28) {stable cube, but a jump}; \node at (9.1,.28) {the cube becomes unstable};
\end{tikzpicture}
\end{center}

The middle region will be explained in Section 5. There is a similar result for the double tetrahedron. Let $t_5$ be defined as $t_1,t_2,t_3$, with tensor operators of rank $5$. By the same computation as in Lemma~\ref{coordinates} we have $t_5=\frac{36}{143}(1-9p_0)+\frac9{143}t_1-\frac{14}{13}t_3$.

\begin{thm}\label{tet}
The double tetrahedron is the only unit vector with $p_0=t_1=t_5=0$, up to rotations and phases. So if $a(\zeta)$ is a constant plus a combination of $p_0,t_1,t_2,t_5$, with positive coefficients, then the double tetrahedron is its unique minimum.
\end{thm}

\begin{proof}
The double tetrahedron satisfies $p_0=t_1=t_2=t_5=0$, by its symmetry and by the table, and this gives the second statement. Conversely, let $p_0=t_1=t_5=0$. Then $\zeta$ and $\theta\zeta$ are orthogonal, and they span a plane $W$. The moments of $\zeta$ of rank $k$ are given by the component of spin $k$ of $\zeta\otimes\theta\zeta$. So for a basis $F,G$ of $W$, written as forms of degree $8$, the transvectants of order $3$ and $7$ are $0$, and this does not depend on the basis.

At each point we can choose the basis such that the orders of vanishing are $i<j$. The leading term of the transvectant of order $3$ is $0$ only if $(i,j)$ is $(0,1),(0,2),(6,8)$ or $(7,8)$. The last 2 cases give a common root of order at least $6$. By time reversal the opposite point would be another one, and this is impossible for the degree $8$. So $F,G$ have no common root. The map $F/G$ has degree $8$, so it has a critical point, and there the orders are $(0,2)$. We put this point at $y=0$, and we arrange that the first 3 coefficients are $1,0,0$ for $F$ and $0,0,1$ for $G$. Then the equations give, with $\alpha_i$ for $F$,
\[
 \alpha_5=\alpha_7=\alpha_3\alpha_4=0 ,\qquad\alpha_6=28\alpha_3^2 ,\qquad\alpha_8=49\alpha_4^2 ,
\]
and they determine $G$, see \texttt{forms.py}. We cannot have $\alpha_3=\alpha_4=0$, since then $F=x^8$ and $G=28x^6y^2$ have a common root. So up to the scale there are 2 solutions, with $\alpha_3=0$ and with $\alpha_4=0$. Both of them are the plane $W_0$ spanned by the double tetrahedron and by its image under $\theta$, seen from the middle of an edge and from a vertex.

So $W=hW_0$ with $h\in SL_2(\mathbb C)$. Both planes are invariant under $\theta$, and $\theta h\theta^{-1}=(h^*)^{-1}$, so $h^*h$ preserves $W_0$. If $h^*h$ is not a multiple of the identity, then its eigenvalues on the forms of degree $8$ are different, and $W_0$ is spanned by 2 monomials in some orthonormal coordinates. These must be $x^8$ and $y^8$, since there are no common roots, but $W_0$ contains no such form, because the transvectant of order $3$ of these 2 monomials is not $0$. So $h$ is a rotation. In $W_0$ the condition $p_0=0$ gives only the double tetrahedron and its image, which is a rotation of it.
\end{proof}

For independent Gaussian lengths the condition of the theorem holds with probability $10$ percent, and this explains a large part of the region where the double tetrahedron wins, which has probability $14$ percent.

\begin{question}
What is the list of all the internal ground states for spin $4$?
\end{question}

This question is open. In our numerical search there are the 5 states of the table, which appear with a positive probability, a few others, and also continuous families of states which depend on the lengths. For spin $3$ a similar classification is in~\cite{KS}, by using symmetries, and the thermal properties of the cube are studied in~\cite{SM}. The fact that the polyhedra have no average spin, and more generally no moments of small rank, is well known in the theory of anticoherent states~\cite{CPK,Zi}.

\section{Small clouds and large clouds}

For a number $c>0$ let $E_c(f)=\int\frac12|\nabla f|^2+Uf^2+2\pi cf^4$ be the energy of a gas without spin, of scattering length $c$, and let $f_c$ be its positive minimizer with $\mathcal N$ atoms. If $\zeta$ is a critical point of the function $a(\zeta)$ without magnetization, then $f_c\zeta$ with $c=a(\zeta)$ is a stationary state, because the magnetic force on it is $0$. Its energy is $E_c(f_c)$. We have to compare these clouds with the magnetic ones.

\begin{thm}\label{all}
Let $c'$ be the minimum of $a'(\zeta)=a(\zeta)-a_d|v|^2$, with $v=\frac14\langle S\zeta,\zeta\rangle$, over the unit vectors, and assume that $c'>0$. For every trap and for every condensate we have $E(\psi)\geq E_{c'}(|\psi|)$. If the minimum $c'$ is attained at a vector $\zeta$ without magnetization, then $f_{c'}\zeta$ is a ground state, for all the sizes and in all the traps.
\end{thm}

\begin{proof}
We have $|\nabla\psi|\geq|\nabla|\psi||$. By Lemma~\ref{shift} the interaction energy is at least $2\pi\int a'(\psi/|\psi|)\rho^2$, which is at least $2\pi c'\int\rho^2$. If $v=0$ then the energy of $f_{c'}\zeta$ is $E_{c'}(f_{c'})$, and this is the minimum of the right side.
\end{proof}

This generalizes the condition $b\geq a_d$ of~\cite{CL}, for a gas which never becomes a magnet. The condition $c'>0$ is natural. If $c'<0$, then a state with $\Pi M=0$ and with the internal state close to the minimum of $a'$ has a negative interaction energy, and by compressing it we see that the energy is not bounded from below, for any number of atoms. The gas collapses. Now let us look at the 2 limits.

\begin{thm}\label{two}
Assume that $c'>0$. Let $\psi$ be a ground state with $\mathcal N$ atoms in a harmonic trap.

$(1)$ If the trap is spherical and $\mathcal N\to0$, then the distance between $\psi/\sqrt{\mathcal N}$ and the set of functions $\varphi_0\zeta$, where $\varphi_0$ is the lowest state of the trap and $\zeta$ is a minimum of $a(\zeta)$, tends to $0$.

$(2)$ If $\mathcal N\to\infty$, in any harmonic trap, then with $\zeta=\psi/|\psi|$ we have
\[
 \frac{E(\psi)}{E_{c'}(f_{c'})}\to1 ,\qquad\frac{\int(a'(\zeta)-c')\,\rho^2}{\int\rho^2}\to0 ,\qquad\frac{\int|\Pi M|^2}{\int\rho^2}\to0 ,
\]
so in the mean the internal state minimizes $a'(\zeta)$, and the stray field disappears.
\end{thm}

\begin{proof}
(1) We use the norm given by the energy of the trap, which controls the norm of $L^4$. The interaction energy per atom is $O(\mathcal N)$, so the distance from $\psi/\sqrt{\mathcal N}$ to the lowest level of the trap is $O(\sqrt{\mathcal N})$. By projecting the stationary equation on the orthogonal of this level, and by using the gap, we see that it is even $O(\mathcal N)$. So $\psi/\sqrt{\mathcal N}=\varphi_0\zeta+O(\mathcal N)$ for some unit vector $\zeta$, up to the normalization. For the density $\varphi_0^2$ of a spherical trap we have $\int|\Pi(\varphi_0^2v)|^2=\frac13|v|^2\int\varphi_0^4$, by symmetry, so the magnetic energy of $\varphi_0\zeta$ is $0$. The energy per atom is therefore
\[
 \tfrac32+2\pi\mathcal N\,a(\zeta)\int\varphi_0^4+O(\mathcal N^2) ,
\]
uniformly in $\zeta$, and the limits of $\zeta$ must be minima of $a(\zeta)$.

(2) We put $\psi(x)=\mathcal N^{1/5}\psi'(x/\mathcal N^{1/5})$, so that $\int|\psi'|^2=1$. By Lemma~\ref{shift} the energy divided by $\mathcal N^{7/5}$ is
\[
 \int U\rho'+2\pi c'\rho'^2+2\pi(a'(\zeta)-c')\rho'^2+6\pi a_d|\Pi M'|^2+\tfrac12\mathcal N^{-4/5}|\nabla\psi'|^2 .
\]
The minimum of the first 2 terms is attained at the profile $\rho_*$ of Thomas and Fermi. All the other terms are positive or zero. So it is enough to find a test function for which they tend to $0$. Let $\zeta_0$ be a unit vector with $a'(\zeta_0)=c'$, and assume that its spin points along $x$, or that it is $0$. As in~\cite{CL} we use a helix,
\[
 \psi'=\sqrt{\rho_\epsilon}\,e^{-ikzS_z}\zeta_0 ,\qquad M'=|v|\,\rho_\epsilon\,(\cos kz,\sin kz,0) ,
\]
where $\rho_\epsilon$ is $\rho_*$ modified at the distance $\epsilon$ from the boundary, so that $\int|\nabla\sqrt{\rho_\epsilon}|^2=O(\log\frac1\epsilon)$. The internal state is everywhere a rotation of $\zeta_0$, so it minimizes $a'$. The Fourier transform of $M'$ consists of 2 copies of the one of $\rho_\epsilon$, moved by $\pm k$ along $z$, with polarizations orthogonal to $z$. At the point $p\pm ke_z$ the longitudinal part is at most $C|p|/k$ times the total, so $\int|\Pi M'|^2\leq Ck^{-2}\int|\nabla\rho_\epsilon|^2$. The kinetic term is $O(\mathcal N^{-4/5}(k^2+\log\frac1\epsilon))$. With $k=\mathcal N^{1/5}$ and $\epsilon=\mathcal N^{-2/5}$ all the terms tend to $0$. For the ground state it follows that the last 3 terms tend to $0$, and that $\rho'\to\rho_*$ in $L^2$, since the first 2 terms are the minimum plus $2\pi c'\int(\rho'-\rho_*)^2$ plus a positive term. The gas without spin with length $c'$ has the same limit, and we obtain all the statements.
\end{proof}

With Theorem~\ref{all} this proves Theorem~\ref{A}. What does it say about the magnetism? Since 2 magnetic minima can have different polarizations, what counts is only if $v$ is $0$ or not. If all the minima of $a'$ are magnetic, then $\int|M|^2/\int\rho^2$ remains larger than a positive constant for large clouds, by (2). So we have the following trichotomy, except for the boundary cases where a minimum is not unique.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|l|l|}
\hline
minimum of $a(\zeta)$&minimum of $a'(\zeta)$&the gas in a spherical trap\\
\hline
not magnetic&not magnetic&never a magnet\\
\hline
not magnetic&magnetic&a magnet when the cloud is large\\
\hline
magnetic&magnetic&a magnet for small and large sizes\\
\hline
\end{tabular}
\end{center}

The fourth combination does not exist. Indeed, if $\zeta$ minimizes $a'$ and $v=0$, then $a(\zeta)=a'(\zeta)\leq a'(\eta)\leq a(\eta)$ for all $\eta$, so $\zeta$ minimizes $a$ too. The dipoles can create the magnetism, and they never destroy it. More precisely, for fixed lengths $a_J$ the number $|v|^2$ for the minimum of $a-a_d|v|^2$ is an increasing function of $a_d$, as one can see by comparing 2 values of $a_d$.

In a trap which is not spherical the small clouds feel the dipoles. If $\tau_1,\tau_2,\tau_3$ are the demagnetizing factors of the cloud, as in~\cite{CL}, then the same proof shows that $\zeta$ minimizes
\[
 a(\zeta)+a_d\sum_i(3\tau_i-1)\,v_i^2 .
\]
In a very long trap the factor along the axis tends to $0$, and the term $-a_dv_3^2$ appears. So a small cloud in a long trap uses the lengths $a_J'$ too, as a large cloud. This gives a way of testing the second problem with few atoms.

Large clouds have one more property. By (2) the magnetization becomes a field without divergence, and so the total magnetization per atom tends to $0$, exactly as in~\cite{CL}. But here the spins do not have to be fully polarized. If the minimum of $a'$ is the state $|3\rangle$, for instance, then the polarization is $\frac34$ almost everywhere, in the limit.

\begin{question}
In a spherical trap, for which lengths is there exactly one transition, when the number of atoms goes from $0$ to $\infty$?
\end{question}

Between the 2 limits the cloud can visit other internal states, and the magnetization does not have to be created in one step. We will study in detail one case, where the first state is the cube.

\section{The cube and its instabilities}

We want to find the size where a cloud without magnetization becomes unstable. First we compute how much the contact forces resist to the magnetization. We say that a unit vector $\zeta$ is isotropic if $\langle S\zeta,\zeta\rangle=0$, and if the real parts of $\langle S_i\zeta,S_j\zeta\rangle$ form a multiple of the identity matrix. This multiple is then $\frac{s(s+1)}3$. The cube and the double tetrahedron are isotropic, because of their symmetries.

\begin{lem}\label{resist}
Let $\zeta$ be isotropic, and assume that it is invariant under a group of rotations, up to phases, which acts irreducibly on $\mathbb R^3$. For a unit vector $e$ let $\zeta_\epsilon$ be the vector $\zeta+\epsilon(e\cdot S)\zeta$, normalized. Then
\[
 a(\zeta_\epsilon)=a(\zeta)+b\,|v(\zeta_\epsilon)|^2+O(\epsilon^3) ,\qquad b=\frac3{(s+1)^2}\sum_JX_J\,p_J(\zeta)\,a_J ,
\]
where $v(\zeta)=\frac1s\langle S\zeta,\zeta\rangle$, and where $X_J=\frac{J(J+1)}2-s(s+1)$ for a general spin $s$.
\end{lem}

\begin{proof}
Let $\Psi=\zeta\otimes\zeta$, and let $J_i=S_i\otimes1+1\otimes S_i$. We have
\[
 (\zeta+\epsilon S_i\zeta)\otimes(\zeta+\epsilon S_i\zeta)=\Psi+\epsilon J_i\Psi+\epsilon^2(S_i\otimes S_i)\Psi .
\]
The first order term of $|P_J(\cdot)|^2$ is $2\langle J_iP_J\Psi,P_J\Psi\rangle$. This is the component $i$ of a vector which is invariant under the group, so it is $0$. The second order term is $|J_iP_J\Psi|^2+2Re\langle P_J(S_i\otimes S_i)\Psi,\Psi\rangle$. As a function of the direction it is a quadratic form which is invariant under the group, so it is a third of the sum over $i=1,2,3$. This sum is $J(J+1)p_J+2X_Jp_J$. The normalization adds $-2\cdot\frac{s(s+1)}3p_J$, for each direction. In total we obtain for each $J$
\[
 \frac13\big(J(J+1)+2X_J-2s(s+1)\big)\,p_J=\frac43\,X_J\,p_J ,
\]
because $J(J+1)=2X_J+2s(s+1)$. On the other hand $v(\zeta_\epsilon)=\frac{2\epsilon}s\cdot\frac{s(s+1)}3\,e+O(\epsilon^2)$, so $|v|^2=\frac49(s+1)^2\epsilon^2+O(\epsilon^3)$, and the quotient is the number in the statement.
\end{proof}

The formula holds for every spin, for instance for the icosahedron of spin $6$. It is about the directions $S_i\zeta$ only. For the cube this is enough, because the other directions are independent of them, as we will see, and for the double tetrahedron we do not know this. If we replace $a_J$ by $a_J'$, then $b$ becomes $b-a_d$, as it should be. For the cube we find the constant $b$ of the introduction, and for the double tetrahedron we have
\[
 b_{tet}=\frac{31024\,a_8}{53625}+\frac{112\,a_6}{4125}-\frac{512\,a_4}{1001}-\frac{544\,a_2}{5775} .
\]
As a check, if $a_J=\bar a+\frac b{16}X_J$, which is the model with 1 length for the spins, then the formula gives $b$ in both cases.

If the state $\zeta$ is a minimum of $a(\zeta)$, then $b\geq0$. For $b>a_d$ a small magnetization costs energy at all the sizes. For $b<a_d$ it costs energy in a small cloud, because of the kinetic energy. We consider the cloud $f\zeta$, with $c=a(\zeta)$ and $f=f_c$, and we put $g=4\pi c$ and
\[
 L=-\frac12\Delta+U+gf^2-\mu ,\qquad\kappa=\frac{8\pi}3\cdot\frac{s+1}s\,(a_d-b)=\frac{10\pi}3\,(a_d-b) ,
\]
so that $Lf=0$. Let $\kappa_1$ be the minimum of $\langle Lu,u\rangle/\int f^2|u|^2$ over the functions $u(r,z)e^{i\varphi}$. The number $\kappa_1/g$ depends only on $g\mathcal N$ and on the trap, and it was studied in~\cite{CL}.

\begin{thm}\label{birth}
Let $\zeta$ be as in Lemma~\ref{resist}, with $0<b<a_d$.

$(1)$ In a round trap, if $\kappa>\kappa_1$ then $f\zeta$ is unstable. The perturbation is a vortex, with magnetization along the circles around the axis of the trap.

$(2)$ In a spherical trap, if $\zeta$ is the cube, if it minimizes $a(\zeta)$ and if $\kappa\leq\kappa_1$, then the second variation of the energy at $f\zeta$ is positive or zero, for all the perturbations which are odd in $x$.
\end{thm}

\begin{proof}
We consider the perturbations $\delta=f\,(\alpha\cdot S)\zeta$, where $\alpha:\mathbb R^3\to\mathbb R^3$ is a vector field. They are orthogonal to $f\zeta$ at each point, and $|\delta|^2=\frac{s(s+1)}3f^2|\alpha|^2$. The magnetization at the first order is $M=\frac{2(s+1)}3f^2\alpha$. By Lemma~\ref{resist} and by Lemma~\ref{shift} the second variation of the energy is
\[
 \frac{s(s+1)}3\left(\langle L(f\alpha),f\alpha\rangle-\kappa\int f^4|\alpha|^2+\frac{3\kappa a_d}{a_d-b}\int|\Pi(f^2\alpha)|^2\right) .
\]
Indeed, the quotient of $|M|^2$ and of $f^2|\delta|^2$ is $\frac{4(s+1)}{3s}$, and $2\pi(a_d-b)$ times this number is $\kappa$.

(1) We take $f\alpha=u(r,z)\,\widehat\varphi$, where $\widehat\varphi$ is the unit vector tangent to the circles around the axis. Then $f^2\alpha$ has no divergence, and the last term is $0$. The 2 components of $f\alpha$ are the real parts of functions $u(r,z)e^{i\varphi}$, up to constants, so for the best $u$ the bracket is $(\kappa_1-\kappa)\int f^2u^2$.

(2) The representation of spin $4$ is the sum of 4 different irreducible representations of the group of the cube, of dimensions $1,2,3,3$. The cube $\zeta$ spans the first one, and one of the other 2 of dimension $3$ is spanned by the vectors $S_i\zeta$. We have $\theta\zeta=\zeta$, and $\theta$ commutes with the rotations, so it separates the real and the imaginary parts in each representation. By the lemma of Schur the second variation of the contact energy is a multiple of $f^2|\delta|^2$ on each of these parts, and the parts do not mix. Except for the direction of $\zeta$ itself, where we have the operator $L+2gf^2$ for the real part and $L$ for the imaginary one, the multiples are positive or zero, since $\zeta$ minimizes $a(\zeta)$. So these terms are at least $\langle L\delta,\delta\rangle\geq0$. The dipoles act only on the magnetization, which at the first order comes only from the vectors $S_i\zeta$ with real coefficients. There we have the bracket above, and we can neglect the last term. If $\alpha$ is odd, then each component $u$ of $f\alpha$ is odd, and in a spherical trap the lowest value of $\langle Lu,u\rangle/\int f^2u^2$ on these functions is attained for spherical harmonics of degree $1$, so it is $\kappa_1$.
\end{proof}

At $\kappa=\kappa_1$ there are 3 independent perturbations, since in a spherical trap the axis of the vortex can have any direction with respect to the cube. We come back to this in the next section. First we compute the size.

\begin{thm}\label{number}
In a spherical harmonic trap, when $b\to a_d$ and the other constants are fixed, the critical number of atoms given by $\kappa=\kappa_1$ satisfies
\[
 \mathcal N_c\sim\frac l{15\,c}\left(\frac{3\,\Lambda\,s\,c}{2(s+1)(a_d-b)}\right)^{5/4} ,\qquad12.883<\Lambda<12.884 ,
\]
where $c$ is the scattering length of the state $\zeta$.
\end{thm}

\begin{proof}
By~\cite{CL} we have $4\kappa_1\mu^2/g\to\Lambda$ when $g\mathcal N\to\infty$, with $\omega=1$, where $\Lambda$ is the lowest value of $\int(1-|x|^2)|\nabla u|^2/\int(1-|x|^2)^2u^2$ on the odd functions on the unit ball. When $\kappa\to0$ the critical value of $g\mathcal N$ tends to $\infty$, so $(2\mu)^2\sim\Lambda g/\kappa$. Here $g/\kappa=\frac{3sc}{2(s+1)(a_d-b)}$. The formula of Thomas and Fermi, $2\mu=(15\mathcal Nc)^{2/5}$ with $l=1$, gives the result.
\end{proof}

With $s=4$ the bracket is $6\Lambda c/5(a_d-b)$. For the state $|0\rangle$, whose 8 points are at 2 opposite poles, the computation in~\cite{CL} gives $\kappa=4\pi\frac{s+1}s(a_d-b)$, with its own constant $b$. So for equal constants the quotient of the 2 critical numbers is $(\frac32)^{5/4}$. In the next table we have the exact solution of $\kappa=\kappa_1$ for the cube, for $^{142}$Nd in a trap of 110 Hz, computed by \texttt{critical.py}, and the formula. In all these cases the vortex comes before the even instability, studied below.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|c|c|}
\hline
$b$, in Bohr radii&$1$&$2$&$3$&$4$&$5$&$6$\\
\hline
$c=60$, critical number&$10600$&$13300$&$17800$&$26200$&$46500$&$142000$\\
\hline
$c=100$, critical number&$11700$&$14900$&$20000$&$29400$&$52400$&$161000$\\
\hline
$c=100$, formula&$11200$&$14300$&$19300$&$28700$&$51400$&$160000$\\
\hline
$c=150$, critical number&$12800$&$16300$&$21900$&$32400$&$57700$&$178000$\\
\hline
\end{tabular}
\end{center}

The numbers depend very little on the scattering length $c$, because for $b\to a_d$ they are proportional to $c^{1/4}$. So the important unknown is $b$. If the cube wins in neodymium and if $b$ is between $1$ and $6$ Bohr radii, then the critical number is of the order of $10^4$ or $10^5$ atoms, and these are usual sizes for a condensate. If $b>6.7$, then the cube is always locally stable for these perturbations.

It remains to look at the perturbations which are even in $x$. They contain the uniform magnetization, which costs only the energy $b|v|^2$ in a spherical trap. Let $e$ be a unit vector, and let $Y=\frac1{\sqrt2}(3n(n\cdot e)-e)$ with $n=x/|x|$. The magnetic perturbations of degree $0$ are coupled by the dipoles to those of degree $2$, and they have the form $f\alpha=u_0(r)e+u_2(r)Y$. For a radial function $A$ we have
\[
 3\,\Pi(Ae)=Ae+\sqrt2\,(TA)\,Y ,\qquad(TA)(r)=A(r)-\frac3{r^3}\int_0^rA(t)\,t^2dt ,
\]
by computing the second derivatives of the potential of $A$, and $T$ is an isometry for the measure $r^2dr$. So the bracket in the proof above is the following quadratic form, with $K=\frac{10\pi}3a_d$ and $\tau=b/a_d$,
\[
 \langle Lu_0,u_0\rangle+\langle Lu_2,u_2\rangle+K\Big(\tau\int f^2u_0^2+(1+\tau)\int f^2u_2^2+2\sqrt2\int fu_2\,T(fu_0)\Big) .
\]
Here $L$ acts on $u_2$ as on a function of degree $2$. The program \texttt{even.py} computes the lowest value of this form.

\begin{thm}\label{first}
Let the cube minimize $a(\zeta)$, in a spherical trap, with $c=a_c$ and $a_d$ fixed.

$(1)$ If $b$ is close enough to $a_d$, then the second variation at the cube is positive or zero for $\kappa\leq\kappa_1$, for all the perturbations. So the vortex is the first instability.

$(2)$ If $b$ is close enough to $0$, then the cube becomes unstable for a perturbation which is even in $x$, at a size where it is stable for the odd ones.
\end{thm}

\begin{proof}
(2) We fix the number of atoms. For $b=0$ and $u_0=f,u_2=0$ the form is $0$. The coefficient of $u_2$ in the mixed term is $T(f^2)$, which is not $0$, so a small $u_2$ with the good sign makes the form negative. This remains true for $b>0$ small. On the other hand, $\mathcal N\kappa_1/g$ is bounded from below when $\mathcal N\to0$, because of the gap between the first 2 levels of the trap. So for a small number of atoms the odd perturbations are stable, for all $b>0$.

(1) By Theorem~\ref{birth} and its proof we have to consider only the magnetic perturbations which are even. Suppose that there are such perturbations $u=f\alpha$, with a negative energy, for a sequence $b\to a_d$ with $\kappa\leq\kappa_1$. This means that $\langle Lu,u\rangle<\kappa\int f^2|u|^2$ and $\int|\Pi(fu)|^2<\frac13(1-\frac b{a_d})\int f^2|u|^2$, and here $\kappa\to0$. If the number of atoms is bounded, then $u$ approaches a constant vector times $f$, since the gap of $L$ above $f$ is uniform. For such a vector field the quotient of $\int|\Pi(fu)|^2$ and $\int f^2|u|^2$ is $\frac13$, and this is a contradiction. So $\mathcal N\to\infty$. We take $\sqrt{2\mu}$ as the unit of length, and $w=gf^2/\mu$, which tends to $W=(1-|x|^2)_+$. With $\int w^2|\alpha|^2=1$ we have
\[
 \int w|\nabla\alpha|^2\leq\frac{4\mu^2\kappa_1}g\to\Lambda ,\qquad\int|\Pi(w\alpha)|^2\to0 .
\]
Inside the ball we have compactness. Near the boundary we use that $w$ is decreasing, so that for $r\geq\frac12$ the integral over the sphere of $w(r)|\alpha(rn)|^2$ is bounded, by the inequality of Cauchy and Schwarz on the radius. Therefore $\int_{r>1-\delta}w^2|\alpha|^2$ is at most a constant times $\int_{r>1-\delta}wr^2dr$, and this is small. So after passing to a subsequence $w\alpha$ converges to $W\alpha_*$ in $L^2$, with norm $1$, with no divergence, and with compact support. In particular $\int W\alpha_*=0$.

Now we decompose the components of $\alpha_*$ in spherical harmonics. The degrees are even. For a degree $j\geq2$ we have $\int W|\nabla\alpha|^2\geq6\int W|\alpha|^2/r^2\geq24\int W^2|\alpha|^2$, because $r^2W\leq\frac14$. The part of degree $0$ has integral $0$ with the weight $W$. With $x=r^2$ the quotient of $\int W|\nabla\alpha|^2$ and $\int W|\alpha|^2$ becomes larger than the one for the polynomials of Jacobi, for the weight $x^{1/2}(1-x)$, where the first value after $0$ is $4\cdot\frac72=14$. So $\int W|\nabla\alpha_*|^2\geq14$, and this contradicts $\Lambda<12.884$.
\end{proof}

This proves Theorem~\ref{C}. In the next picture we have the 2 critical numbers for $^{142}$Nd at 110 Hz, as functions of $b$, for the family with $a_0=100-\frac{15}4b$, $a_2>100$ and $a_4=a_6=a_8=100$.

\begin{center}
\begin{tikzpicture}[x=2.6cm,y=.115cm,>=stealth,font=\small]
\draw[->] (0,0)--(4.3,0) node[right] {$b$}; \draw[->] (0,0)--(0,38) node[above] {thousands of atoms};
\foreach \x in {1,2,3,4} \draw (\x,.5)--(\x,-.5) node[below] {$\x$};
\foreach \y in {10,20,30} \draw (.03,\y)--(-.03,\y) node[left] {$\y$};
\draw[magenta,very thick] plot[smooth] coordinates {(0,9.61) (.1,9.82) (.25,10.1) (.5,10.6) (.75,11.14) (1,11.73) (1.5,13.12) (2,14.84) (2.5,17.03) (3,19.89) (4,29.31)};
\draw[blue,very thick] plot[smooth] coordinates {(0,0) (.1,.438) (.25,1.694) (.5,5.124) (.75,9.723) (1,14.8) (1.25,19.87) (1.5,24.74) (1.75,29.46) (2,34.13)};
\fill (.83,11.33) circle (1.8pt);
\node[magenta] at (3.75,19) {odd: vortex}; \node[blue] at (1.95,27.5) {even}; \node at (2.7,6) {stable cube};
\end{tikzpicture}
\end{center}

The curves meet at $b=0.83$ Bohr radii. When $b\to0$ the even instability appears at $X\sim7.78\,b/a_d$, according to \texttt{weak.py}. We will see that for such small $b$ the ground state changes even earlier.

How fast is the instability of the vortex type? The perturbations of $f\zeta$ of the type $f\,(\alpha\cdot S)\zeta$ and $if\,(\beta\cdot S)\zeta$ are coupled by the time evolution. The second type is a rotation of the internal state, so it does not see the contact forces, and for the vortex we get the operator $L(L-\kappa f^2)$, as in~\cite{CL}. If its lowest eigenvalue is $-\lambda^2<0$, then the vortex grows as $e^{\lambda t}$, in the linear approximation. If it is $\nu^2>0$, then the cloud oscillates with the frequency $\nu$. Here are the numbers for the example of the introduction, where $c=98.89$ and $b=2.67$.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|c|c|c|}
\hline
atoms&$4000$&$8000$&$12000$&$16000$&$20000$&$30000$&$50000$\\
\hline
frequency, in Hz&$27$&$17$&$11$&$5.7$&&&\\
\hline
growth time $1/\lambda$, in milliseconds&&&&&$29$&$14$&$11$\\
\hline
\end{tabular}
\end{center}

So a slow oscillation announces the vortex, as for europium. The times are longer by a factor between $3$ and $5$ than for europium with the same number of atoms, and they are still short compared with the usual life of a condensate.

\section{Jumps and continuous transitions}

The number $\mathcal N_c$ is a limit for the local stability of the cube. Is it also the place where the ground state changes? For europium, with 1 length for the spins, the answer was positive in an important class of states. For 5 lengths the cube can lose against a state which is far from it. There are 2 different measures of the resistance to magnetism. The first one is $b$, the curvature of the function $a(\zeta)$ at the cube. The second one is the gap $a(\eta)-a_c$ to a magnetized state $\eta$. For $\eta=|4\rangle$ this is $a_8-a_c$. In the model with 1 length both of them are equal to $b$, but in the family of Theorem~\ref{boundary} the gap is $\frac19A$ and the curvature is $\frac4{15}A$.

\begin{thm}\label{jump}
Let $(a_0,a_2,a_4,a_6,a_8)=(\bar a-A,\bar a+B,\bar a,\bar a,\bar a)$, with $A,B>0$ and $\frac A9<a_d\leq\frac{4A}{15}$ and $a_d<\bar a$. In a spherical trap the cube is the unique ground state for small clouds, up to rotations and phases, and it is locally stable for all the sizes. But there is a finite size where another ground state exists, which has a magnetization, and at larger sizes arbitrarily close to it the cube is not a ground state.
\end{thm}

\begin{proof}
Here $b=\frac{4A}{15}\geq a_d$. We first look at the function $a(\zeta)$ near the cube. The vectors orthogonal to $\zeta$ are the sum of the parts where $\theta$ is $1$ or $-1$. On the second part $1-9p_0$ has a positive second variation, by Lemma~\ref{bound}. On the first part the second variation of $p_2$ is positive, except for the 3 rotations, as one can see by computing its derivatives, see \texttt{penalty.py}. So the second variation of $a(\zeta)$ is positive in all the directions, except for the rotations and the phase.

Then we look at the cloud $f\zeta$. For the magnetic perturbations we have the bracket in the proof of Theorem~\ref{birth}, where now $\kappa\leq0$. It is positive, since for $\kappa=0$ it can be $0$ only for $f\alpha=fe$ with a constant vector $e$, and then the last term is not $0$. For the other ones we use $L\geq0$ and the first step. So the second variation is positive in all the directions, except for the symmetries, with a bound which is uniform when $\mathcal N$ is in a compact subset of $(0,\infty)$. The cube is locally stable. For $\mathcal N\to0$ the ground states approach $\varphi_0\zeta$, where $\zeta$ is a cube, by Theorem~\ref{two}. The perturbations orthogonal to $\varphi_0$ have a gap, and their coupling with the others is of order $\mathcal N$, so by the first step the energy near the cube is minimal only at the cube, for small $\mathcal N$.

By Theorem~\ref{two} and Theorem~\ref{boundary} the cube is not a ground state for large $\mathcal N$. Let $\mathcal N_0>0$ be the infimum of the sizes where it is not a ground state. We take such sizes $\mathcal N_i\to\mathcal N_0$, with ground states $\psi_i$. A subsequence converges to a ground state $\psi$ for $\mathcal N_0$, by compactness in the trap. By the uniform local stability $\psi$ is not a cube. The cube is a ground state for $\mathcal N_0$ too. If $\psi$ had no magnetization, then by $a(\zeta)\geq a_c$ it would be a scalar function times a constant cube. So $\psi$ is magnetic.
\end{proof}

This is the first part of Theorem~\ref{D}. By continuity the same holds for $b$ slightly smaller than $a_d$, and then the ground state changes much before the size $\mathcal N_c$, which tends to $\infty$. There is also a jump for $b$ close to $0$ in the family of the theorem. For small clouds a polarized cloud has the energy of a gas with length $a_8-\xi Xa_d$, with $\xi=0.1466$, by~\cite{CL}. The gap is $a_8-a_c=\frac5{12}b$, so for $X>2.84\,b/a_d$ the polarized cloud is better than the cube, and the even instability comes only at $X\sim7.78\,b/a_d$.

In our example, with lengths $90,110,100,100,100$, we have $b=2.67$, and
\[
 a_8-a_c=100-98.89=1.11 ,
\]
so the gap is smaller than the curvature, and both are smaller than $a_d$. For large clouds the minimum of $a'(\zeta)$ is $a_8'=93.32$, by Theorem~\ref{boundary}, and this is smaller than $a_c$ by $5.57$. The even instability is absent here for all the sizes smaller than $\mathcal N_c$, according to \texttt{even.py}.

We have minimized the energy numerically for this example. The program \texttt{gas.py} works in 3 dimensions, with 9 components on a cubic grid, with all the 5 lengths and with the magnetic forces. The best vortex is axisymmetric. Its component $|m\rangle$ has the winding number $-m$, its magnetization follows the circles around the axis, and it has no stray field. The next table is computed by \texttt{jump.py}. It contains the number $X$, the number of atoms, the difference between the energies per atom of the vortex and of the cube, as a frequency, and the quotient $q=\int|M|^2/\int\rho^2$ for the vortex.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|c|c|c|}
\hline
$X$&$4.3$&$5$&$6$&$7.10$&$8$&$9$&$10$\\
\hline
atoms&$9800$&$11400$&$13700$&$16200$&$18200$&$20500$&$22800$\\
\hline
difference, in Hz&$2.21$&$1.71$&$0.91$&$0$&$-0.73$&$-1.53$&$-2.31$\\
\hline
quotient $q$&$0.36$&$0.43$&$0.50$&$0.56$&$0.59$&$0.62$&$0.65$\\
\hline
\end{tabular}
\end{center}

The energies are equal at $X=7.10$, or 16200 atoms, and the cube becomes unstable at 17900. For $X=4.1$ the minimization which starts from the vortex ends at the cube. This does not give the precise end of the vortex, since a minimization can leave a state for several reasons. When the energies are equal almost the whole cloud is different. The probability $p_8$, averaged over the cloud with the weight $\rho^2$, is $0.26$ for the cube and $0.68$ for the vortex, and $p_0$ is $0.11$ and $0.03$. In the next picture we have the difference of the energies.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.75cm,>=stealth,font=\small]
\draw[->] (3.4,0)--(10.7,0) node[right] {$X$};
\draw[->] (3.4,-2.6)--(3.4,3) node[above] {Hz};
\foreach \x in {4,5,6,7,8,9,10} \draw (\x,.07)--(\x,-.07) node[below] {$\x$};
\foreach \y in {-2,-1,1,2} \draw (3.45,\y)--(3.35,\y) node[left] {$\y$};
\draw[blue,very thick] (3.4,0)--(7.86,0); \draw[blue,very thick,dotted] (7.86,0)--(10,0);
\draw[magenta,very thick] plot[smooth] coordinates {(4.3,2.214) (4.5,2.076) (5,1.706) (5.5,1.312) (6,.907) (6.5,.496) (6.9,.166) (7.4,-.245) (8,-.733) (9,-1.533) (10,-2.309)};
\fill[blue] (7.86,0) circle (2.2pt);
\node[blue] at (8.6,.4) {end of stability}; \node[blue] at (4.6,.4) {cube}; \node[magenta] at (8.7,-2) {vortex};
\end{tikzpicture}
\end{center}

We have also started the minimization from random states, with \texttt{search.py}. For $X=4$ all the 5 attempts ended at the cube, and for $X=9$ all of them approached the vortex. The state with parallel spins is not competitive here. For $X=4$ it loses against the cube, by $2$ Hz, and for $X=9$ it is not even a local minimum in our computation.

What about the vortex which is born from the cube at $\mathcal N_c$? It keeps some of the structure of the cube, and its axis can point to a face, to a vertex or to an edge of the cube. At the first order the 3 directions are equivalent. In \texttt{axis.py} we minimize the energy, starting from a small vortex with one of these axes. For $X=8$ the energy with respect to the cube is $-0.319$ Hz for the axis through a face and $-0.321$ Hz for the axis through a vertex, and this difference is too small for the precision of our grid. Both are worse than the axisymmetric vortex, which has $-0.73$ Hz. For the axis through an edge the minimization is very slow, and we do not have a clear result. So there seem to be several competing states, and it is not clear which one a real cloud will choose. The numbers suggest a jump at about 16200 atoms, with a hysteresis if the number of atoms is changed slowly, but we have not simulated the dynamics.

Is the transition from the cube always a jump? The answer is negative, and for this purpose we need 5 lengths where the cube resists to large magnetizations much more than to small ones. We consider the function
\[
 H(\zeta)=\frac{20}3\,(1-9p_0)-20\,t_1+\frac{77000}3\,t_2 .
\]
By Lemma~\ref{coordinates} it is of the form $\sum_Jh_Jp_J$, with $3h_J=76900,44221,-11450,-39533,39172$.

\begin{lem}\label{penalty}
For all the unit vectors we have $H(\zeta)\geq\frac1{600}(1-9p_0)^2$. We have $H(\zeta)=0$ only for the cube, and there the second variation of $H$ is $0$ in the directions $S_i\zeta$.
\end{lem}

\begin{proof}
Let $r=1-9p_0$ and $m=|\langle S\zeta,\zeta\rangle|$, so that $m^2=20t_1\leq16r$, by Lemma~\ref{bound}. Let $q$ be the norm of the matrix $Re\langle S_i\zeta,S_j\zeta\rangle-\frac{20}3\delta_{ij}$. Then $q^2=\frac{770}3t_2$, since both sides are invariant quadratic expressions in the quadrupole, with the same value for $|4\rangle$. So $H=\frac{20}3r-m^2+100q^2$. Let $r>0$, let $D=n\cdot S$ where $n$ is the direction of the spin, and let $A=|D\zeta|^2$. We choose the phase of $\zeta$ such that $u=\langle\zeta,\theta\zeta\rangle\geq0$, so that $r=1-u^2$. Since $\theta D=-D\theta$, the vector $D\zeta$ is orthogonal to $\theta\zeta$, and
\[
 R=D\zeta-\frac mr\,(\zeta-u\,\theta\zeta)\quad{\rm satisfies}\quad|R|^2=A-\frac{m^2}r ,\qquad\Big(D^2-\frac{m^2}r\Big)\zeta=DR+\frac mr\,(R+u\,\theta R) .
\]
Let $\eta=|R|^2$. The eigenvalues of $D^2$ are $0,1,4,9,16$, so the distance from $m^2/r$ to this set is at most $(4+2m/r)\sqrt\eta$, and the distance from $A$ to it is at most $\eta+(4+2m/r)\sqrt\eta\leq16\sqrt{\eta/r}$. For $q\leq1$ we have $|A-\frac{20}3|\leq q$, so this distance is at least $\frac43$, and $r\eta\geq\frac1{144}r^2$. Then
\[
 H=r\Big(\frac{20}3-A\Big)+r\eta+100q^2\geq\frac{r^2}{144}-rq+100q^2\geq\Big(\frac1{144}-\frac1{200}\Big)r^2+50q^2 ,
\]
and the first coefficient is larger than $\frac1{600}$. For $q>1$ we have $H\geq100q^2-q\geq99q^2$, which is enough. If $H=0$ then $p_0=\frac19$ and $t_2=0$, so $\zeta$ is a cube, as in the proof of Theorem~\ref{win}. Finally, for $\zeta+\epsilon S_i\zeta$ the terms $\frac{20}3r$ and $m^2$ are both $4(\frac{20}3)^2\epsilon^2$ at the second order. The quadrupole does not change at the first order, because $\theta$ changes the sign of this perturbation. So the second variation is $0$.
\end{proof}

By adding a multiple of $H$ to the contact energy we can penalize the large magnetizations, without changing $a_c$ and $b$, and without changing the critical number for the vortex.

\begin{thm}\label{continuous}
Let $c>a_d$, and let $b<a_d$ be close enough to $a_d$. In a spherical trap, let $\mathcal N_c$ be the infimum of the sizes with $\kappa>\kappa_1$, for these $b,c$. For $h$ large enough, the gas with $a(\zeta)=c+b|v|^2+hH(\zeta)$ has the cube as unique ground state for all $\mathcal N\leq\mathcal N_c$, up to rotations and phases. Just above $\mathcal N_c$ the ground states are magnetic, they tend to the cube when $\mathcal N\to\mathcal N_c$, and at the first order the perturbation is a vortex.
\end{thm}

\begin{proof}
We have $a(\zeta)-a_d|v|^2\geq c-a_d>0$. By Lemma~\ref{penalty} the magnetic perturbations of the cube have the same second variation for all $h$, and the other ones are positive, as in the previous theorem, see \texttt{penalty.py}. By Theorem~\ref{first}, whose proof works also for perturbations with energy $0$, the second variation is positive for $\kappa<\kappa_1$, except for the symmetries, and for $\kappa=\kappa_1$ there are only the additional odd ones with $\Pi(f^2\alpha)=0$. There $f^2\alpha=F(r)Cx$ with a constant matrix $C$. Since $F$ is not constant and not a multiple of $r^{-3}$, the matrix $C$ is antisymmetric, so we have the 3 vortices. The lowest eigenvalue for the vortex is an analytic function of $\mathcal N$, so its zeros are isolated, and it is negative just above $\mathcal N_c$.

Let $h_0>0$ be fixed, and let $E_h$ be the energy per atom, with $E_c$ its value for the cube. The difference $E_h-E_{h_0}$ is $h-h_0$ times a positive multiple of $\int\rho^2H$, and
\[
 \int\rho^2H\geq\frac1{600}\int\rho^2|v|^4\geq\frac1{600}\cdot\frac{(\int|M|^2)^2}{\int\rho^2} ,
\]
by the 2 lemmas and by the inequality of Cauchy and Schwarz. Suppose that for some $h_i\to\infty$ there are ground states $\psi_i$ which are not cubes, with $\mathcal N_i\leq\mathcal N_c$. These sizes do not tend to $0$, because for $h_0$ the cube is the unique ground state of small clouds. Their energy is at most $E_c$, so $\int\rho^2H\to0$, and a subsequence converges to a state which is a cube at each point and with energy at most $E_c$. So the limit is $f\zeta$ with a constant cube $\zeta$. After a rotation we write the difference between $\psi_i$ and the cube as $z+w$, where $z$ is in the space of the vortices, and $w$ is orthogonal to it and to the symmetries. The energy $E_{h_0}$ has no term of order $3$ in $z$ alone, because $z$ is odd, so
\[
 E_{h_0}-E_c\geq C_1|w|^2-C_2|z|^4 ,
\]
and since $\psi_i$ is a ground state we get $|w|=O(|z|^2)$. Therefore $\int|M|^2\geq C_3|z|^2$, and the additional energy is at least $C_4(h_i-h_0)|z|^4$. For large $i$ this is larger than $C_2|z|^4$, so $z=0$ and then $w=0$, which is a contradiction.

Now we fix such a large $h$. When $\mathcal N$ tends to $\mathcal N_c$ from above, the ground states converge to a ground state for $\mathcal N_c$, which is the cube. They are not equal to the cube, since the second variation is negative for the vortex. As before $|w|=O(|z|^2)$, by the stationary equation for $w$, and $z$ is a vortex.
\end{proof}

This finishes the proof of Theorem~\ref{D}. The lengths in this theorem are quite special, and we do not know which one of the 2 behaviors is more common.

\begin{question}
What is the sign of the term of order $4$ in the energy of the vortex, as a function of the $5$ lengths?
\end{question}

If this sign is positive then the vortex is born continuously, at least locally, and if it is negative there is a jump. In the example all the vortices that we found just after $\mathcal N_c$, for $X=8$, have $q>0.5$, and this indicates a negative sign.

\section{The probability of a magnet}

Now we forget the example, and we ask what we can say about the real neodymium. The Van der Waals forces between 2 neutral atoms are $-C_6/r^6$ at large distance. With such a tail, Gribakin and Flambaum~\cite{GF} found that
\[
 a=\bar a\,\Big(1-\tan\big(\Phi-\tfrac\pi8\big)\Big) ,
\]
where $\Phi$ is the phase accumulated by the motion at zero energy, and where the mean scattering length $\bar a$ depends only on $C_6$ and on the mass. For heavy atoms $\Phi$ is very large, and it is not possible to compute it modulo $\pi$. So it is natural to consider it as a random number, and then $a$ has the law of Cauchy, centered at $\bar a$ and with the width $\bar a$. A quarter of the scattering lengths are then negative.

How large is $\bar a$ for neodymium? The values used in~\cite{Py} are $73.7$ for $^{164}$Dy, $72.4$ for $^{168}$Er and $72$ for $^{169}$Tm, in Bohr radii. The outer electrons of these atoms are the same, and $C_6$ is roughly proportional to the square of the polarizability, multiplied by the ionization energy. The polarizability of neodymium is larger, about $208$ atomic units against $163$ and $150$ for dysprosium and erbium~\cite{SN}. By starting from dysprosium or from erbium we get $C_6$ between $2850$ and $3000$ atomic units, and $\bar a=79$ or $80$. This is done in \texttt{meanlength.py}. The table in~\cite{GB}, which covers all the atoms, has $C_6=3560$ for neodymium, and this gives $\bar a=83$. We take $\bar a=80$, and the precise value has little influence. If $\bar a$ goes from $70$ to $90$, then all the probabilities below, for independent lengths, change by less than $1$ percent.

There is a recent result which supports the use of this law for the lanthanides. When the magnetic field varies, the scattering length of 2 polarized atoms goes through a dense sequence of resonances. In~\cite{Py} it is shown that the values obtained in this way follow a law of Cauchy, and that in the average over the unknown potentials the center and the width are both equal to $\bar a$, as above. Note that this law has no average, so $\bar a$ is its center. This was tested in computations with many channels, for 81 potentials of erbium and 30 of thulium, and it is compatible with the measured resonances of erbium. The situation is not exactly ours. We have no field, and 5 lengths instead of a single one, and nothing is said there about the relation between the different values of $J$. What we use is the fact that for these atoms the average over the potentials forgets everything except $\bar a$. Random lengths are also used in~\cite{BW}, for the losses.

We have to say how the 5 phases are related. The splitting between the 5 potentials comes from the orientation of the electrons in the shell $4f$, which is hidden under the outer electrons. So it is small compared with the potential. But since $\Phi$ is large, a small relative change can move $\Phi$ by a number of order $\pi$. Also, the anisotropic part of the forces mixes the $s$ wave of each $J$ with other channels, and the set of these channels depends on $J$. We consider 2 situations. In the first one the 5 phases are independent. In the second one they are of the form $\Phi+\pi w\,\eta_J$, where $\Phi$ is random and common, the numbers $\eta_J$ are independent and uniform between $-\frac12$ and $\frac12$, and $w$ is a number between $0$ and $1$. For $w=1$ we have the first situation, and for $w$ small the contact forces almost do not depend on the spins.

\begin{defn}
We say that a gas with lengths $a_J$ is stable if $a'(\zeta)>0$ for all the unit vectors $\zeta$. It is a magnet for small clouds if the minimum of $a(\zeta)$ has $v\neq0$, and for large clouds if the minimum of $a'(\zeta)$ has $v\neq0$.
\end{defn}

The program \texttt{phases.py} finds the minimum of $a(\zeta)$ for $5000$ random choices of the lengths, with several starting points for each of them. This gives a library of internal states. Then \texttt{odds.py} takes $400000$ random choices of the lengths for each law, and it looks for the minimum in the library. In a test on $400$ other cases, with \texttt{check\_odds.py}, the library and the direct minimization gave the same answer about the magnetism, with $1$ exception. The library can miss a state, and then the gas appears to be more stable than it is. We think that the errors in what follows are of the order of $1$ percent, but this is not a proof, and we give rounded numbers.

For independent phases a gas is stable with probability $51$ percent. All the 5 lengths are positive only with probability $(\frac34)^5$, which is $24$ percent, so in many of the stable gases some of the lengths are negative. The gas is unstable when one of them is too negative. For the stable gases the probabilities for small clouds are as follows.

\begin{center}
\begin{tikzpicture}[x=.2cm,y=.62cm,>=stealth,font=\small]
\foreach \k/\n/\p/\c in {0/{parallel spins}/21/magenta,1/{$|3\rangle$}/8/magenta,2/{other magnets}/12/magenta,3/cube/15/blue,4/octagon/14/blue,5/{double tetrahedron}/12/blue,6/{other states without magnetism}/17/blue}{
 \fill[\c!45] (0,{-\k-.32}) rectangle (\p,{-\k+.32}); \node[left] at (0,-\k) {\n}; \node[right] at (\p,-\k) {$\p$};}
\draw (0,.6)--(0,-6.6);
\end{tikzpicture}
\end{center}

The total for the magnets is $41$ percent. In general the internal state is a surprise, and there is no clear favorite. This is different from the condensates of spin $1$ and $2$, where there are 2 and 3 possibilities~\cite{HY}.

What is the influence of the dipoles? For large clouds we use the lengths $a_J'$. The next table contains the probability of magnetism for small clouds and for large clouds, for several values of $w$. The difference is the probability that the gas becomes a magnet when it grows.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|}
\hline
width $w$ of the phases&$0.05$&$0.2$&$0.5$&$1$\\
\hline
stable&$72$&$67$&$58$&$51$\\
\hline
magnet, small clouds&$52$&$51$&$46$&$41$\\
\hline
magnet, large clouds&$89$&$66$&$52$&$45$\\
\hline
magnet only for large clouds&$37$&$15$&$6$&$3$\\
\hline
\end{tabular}
\end{center}

So the answer depends on $w$. If the 5 phases are independent, the contact forces decide almost everything, and we have a lottery. If the phases are close to each other, then most of the gases are magnets, provided that they are large enough. There is a simple criterion for this.

\begin{prop}\label{limit}
If $c'>0$ and $|a_J-a_8|<\frac{15}{16}a_d$ for all $J$, then the minimum of $a'(\zeta)$ is the state $|4\rangle$, up to rotations and phases. So large clouds are magnets with polarized spins.
\end{prop}

\begin{proof}
For $J<8$ we have $a_J'\geq a_J-\frac1{16}a_d$, and $a_8'=a_8-a_d$. So $a_J'-a_8'\geq a_J-a_8+\frac{15}{16}a_d>0$, and the minimum of $\sum_Ja_J'p_J$ is attained exactly for $p_8=1$.
\end{proof}

For $^{142}$Nd this means that if the 5 lengths differ from $a_8$ by less than $6.3$ Bohr radii, then a large cloud is polarized. When $w\to0$ this condition fails only if the common phase $\Phi$ is close to a resonance, where all the lengths are large. This gives the precise behavior.

\begin{thm}\label{narrow}
Let $a_J=\bar a(1-\tan(U+\pi w\eta_J))$, with $U$ uniform modulo $\pi$ and with $\eta_J$ independent and uniform on $[-\frac12,\frac12]$, and let $a_d<\bar a$. When $w\to0$, the probability that a stable gas is not a magnet for large clouds is $C\sqrt w+o(\sqrt w)$, with
\[
 C=\frac1{q_0}\sqrt{\frac{\bar a}{\pi a_d}}\int_0^\infty F(t)\,dt ,\qquad q_0=\frac12+\frac1\pi\arctan\Big(1-\frac{a_d}{\bar a}\Big) ,
\]
where $F(t)$ is the probability that the minimum of $\sum_J(\eta_J-\frac{t^2}{16}X_J)\,p_J(\zeta)$ is not magnetic. For small clouds the probabilities tend to those for independent uniform lengths.
\end{thm}

\begin{proof}
For $w\to0$ the gas is stable if the common length is larger than $a_d$, up to an error $O(w)$, and this has probability $q_0$. If the distance from $U$ to the pole of the tangent is much larger than $\sqrt w$, then the differences of the lengths are much smaller than $a_d$, and we apply Proposition~\ref{limit}. So let $U=\frac\pi2+x\sqrt w$. For $x<0$ the lengths tend to $-\infty$, and the gas is not stable. For $x>0$ they tend to $\infty$, and they are $\bar a/x\sqrt w-\pi\bar a\eta_J/x^2$, up to a common constant and up to terms which tend to $0$. By symmetry we can replace $-\eta_J$ by $\eta_J$. The internal state for large clouds minimizes $\sum_J(\pi\bar a\eta_J/x^2-a_dX_J/16)p_J$, so the probability that it is not magnetic is $F(t)$ with $t=x\sqrt{a_d/\pi\bar a}$. The density of $x$ is $\sqrt w/\pi$, and we integrate. By Proposition~\ref{limit} the function $F$ is $0$ for $t>4/\sqrt{15}$. For small clouds the common constant and factor do not matter.
\end{proof}

For our constants $q_0=0.736$, and the program \texttt{narrow.py} gives $C=0.46$. For $w=0.01$ the formula gives $4.6$ percent, and the direct computation $4.5$. With uniform lengths the small clouds are magnets with probability $53$ percent, and they are cubes with probability $10$ percent. So for a gas with almost equal lengths, half of the possible gases are magnets already when they are small, and almost all of them are magnets when they are large.

Which side is the correct one for neodymium? For europium the experiments~\cite{Ma,Mi} suggest a splitting of several tens of Bohr radii, against $a=110$, and there the electrons have no orbital momentum. For neodymium we expect a larger effect of the orientation. For erbium and thulium the anisotropy is strong enough to produce the dense spectra discussed in~\cite{Py}. So $w$ is probably not very small, and the first situation is a reasonable assumption, but it is an assumption.

\begin{question}
What is the order of magnitude of the splitting of the $5$ phases, for $2$ atoms of neodymium?
\end{question}

This needs the potentials of the molecule Nd$_2$, for the different orientations, but only with a modest precision. It would be enough to know if the splitting of $\Phi$ is smaller or larger than $\pi$.

\section{Parallel spins and experiments}

It remains to look at the gas where the contact forces prefer parallel spins. Then $|4\rangle$ is the minimum of $a(\zeta)$, and the only length which matters is $a_8$, if the other states are far enough. This is the case with probability $21$ percent above, and also the case of all the large clouds with almost equal lengths. Because it has a single parameter, it gives the cleanest prediction.

\begin{thm}\label{flower}
Suppose that $a_8>a_d$, and that $|4\rangle$ is the unique minimum of $a(\zeta)$, up to rotations and phases. In a spherical trap the small clouds are completely polarized, in the limit $\mathcal N\to0$. But for every $\mathcal N$ the spins are not parallel, and for $\mathcal N\to\infty$ the polarization $\int|M|^2/\int\rho^2$ tends to $1$, while the total magnetization per atom tends to $0$.
\end{thm}

\begin{proof}
Since $|4\rangle$ minimizes $a(\zeta)$ and $-a_d|v|^2$, we have $c'=a_8-a_d>0$. The first statement is Theorem~\ref{two}. For the second one, a stationary state of the form $h(x)\zeta$ has $\langle S\zeta,\zeta\rangle=0$, by a theorem in~\cite{CL}, which holds for all the contact forces which are invariant under rotations. Its energy is then at least the energy of the gas without spin with length $a(\zeta)>a_8$. The state $f_{a_8}|4\rangle$ has a smaller energy, because the magnetic energy of a round density in a spherical trap is $0$, so $h\zeta$ is not a ground state. For the last statement, $|4\rangle$ is the unique minimum of $a'(\zeta)$ too. By Theorem~\ref{two} the polarization tends to $1$ and $\Pi M$ tends to $0$. In the scaled variables a weak limit of $M'$ has no divergence and compact support, so its integral is $0$.
\end{proof}

So the cloud starts as a flower, where the spins are almost parallel and open a little near the boundary, and at some size it becomes a vortex, or another state without stray field. Where does it happen? We use the axisymmetric program \texttt{cloud.py} of~\cite{CL}, for spin $4$, with lengths $a_J=a_8+3a_d(1-\frac1{16}X_J)$, so that the spins are kept polarized by a strong contact force. For other lengths where $|4\rangle$ wins clearly, we expect similar numbers. The size where the flower and the vortex have equal energies is computed by \texttt{flower.py}, for several values of $a_8$, in Bohr radii.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|c|}
\hline
length $a_8$&$60$&$80$&$100$&$134$\\
\hline
$X$&$15.4$&$16.7$&$17.8$&$19.2$\\
\hline
number of atoms, at 110 Hz&$35000$&$38000$&$40000$&$44000$\\
\hline
\end{tabular}
\end{center}

We also compared with 2 other values of the angular momentum about the axis, near the transition for $a_8=100$, and they have larger energies than the best of these 2 states. For europium with $b=0$ the same transition is at 970 atoms, in the trap of the experiment~\cite{CL}. So neodymium, with its weak magnetism, can form a much larger magnet with almost parallel spins, by a factor of about $40$. At this size the polarized cloud of neodymium has the same total magnetic moment as a cloud of $14000$ atoms of europium.

What can be measured? Suppose that somebody has a condensate of $^{142}$Nd, in a trap which is almost spherical. The magnetic field must be small. A field of 1 nT corresponds to $8.4$ Hz per unit of spin, and the energies in Section 5 are of the order of $1$ Hz per atom. So the field has to be smaller than a fraction of 1 nT, and this is more difficult than for europium. For the internal state of the small clouds the condition is weaker, because the contact energies are larger. The clouds of Section 5 have a density of about $2\cdot10^{14}$ cm$^{-3}$ in the center. There a difference of $10$ Bohr radii between 2 states corresponds to about 50 Hz per atom.

Here is our list of predictions, ordered by their dependence on the unknown lengths.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|p{8.5cm}|p{6.6cm}|}
\hline
prediction&what it needs\\
\hline
large clouds follow the $a_J'$, and small ones the $a_J$&nothing, for a stable gas\\
\hline
large clouds are polarized&lengths equal up to $6.3$ Bohr radii\\
\hline
the dipoles never destroy the magnetism&nothing, for a stable gas\\
\hline
flower up to 35000--44000 atoms&parallel spins win, $60\leq a_8\leq134$\\
\hline
vortex in the cube at 11000--178000 atoms&the cube wins, $60\leq a_c\leq150$, $1\leq b\leq6$\\
\hline
equal energies at 16200 atoms&the 5 lengths of the example\\
\hline
magnet with probability 41 percent, cube 15 percent&independent random phases\\
\hline
\end{tabular}
\end{center}

{\em The limits of the model.} We used the mean field theory. For a density of $2\cdot10^{14}$ cm$^{-3}$ and a length of $100$ Bohr radii, the first correction to the chemical potential of a gas without spin is about $3$ percent. This corresponds to $3$ Bohr radii, and it is not small compared with $a_d$. If it does not depend on the internal state, then it changes nothing in the comparisons. But a part of it depends on the state, and it can move the lines between the phases, when 2 states have almost the same energy. The temperature is also neglected. The energies per atom are far below 1 nK, and the condensate is protected only by the fact that all the atoms change together.

{\em Other atoms.} The theorems hold with small changes for every boson with integer spin $s$, with the $s+1$ scattering lengths $a_J$, and with
\[
 a_J'=a_J-\frac{a_d}{s^2}\Big(\frac{J(J+1)}2-s(s+1)\Big) .
\]
For erbium and dysprosium, with spin $6$ and $8$, the dipoles are much stronger, and $a_{2s}'=a_{2s}-a_d$ can become negative. Then the large clouds are not stable in the mean field theory, and one enters the world of the droplets. Neodymium is on the quiet side, since $a_d$ is small compared with $\bar a$, and this is why the picture is simple. Cerium, with spin $4$ too and with $a_d$ of about $16$ Bohr radii, would be between them, but its electron in the shell $5d$ makes the cooling difficult.

{\em Measuring the lengths.} How can one measure the 5 lengths? In a strong field one obtains $a_8$, with polarized atoms. For the other ones there is a method which needs only 2 atoms at a time, as in the experiments with rubidium in~\cite{Wi}. We put 2 atoms in the lowest state $\varphi_0$ of a spherical trap, both with the internal state $|0\rangle$, and we let them interact. At the first order the dipoles have no effect, by symmetry, and the energy is
\[
 k\sum_Ja_JP_J ,\qquad k=\frac{4\pi\hbar^2}m\int\varphi_0^4 .
\]
A magnetic field which is the same for the 2 atoms acts by $B(t)\cdot(S\otimes1+1\otimes S)$, and this commutes with all the $P_J$. So it disappears if we compare with 2 atoms which do not interact, in the same field. Suppose that we can measure the overlap $y(t)$ between the 2 evolutions, with its phase.

\begin{thm}\label{pair}
In this ideal situation we have $y(t)=\sum_Jp_J(|0\rangle)\,e^{-ika_Jt/\hbar}$, with
\[
 9009\,p_J(|0\rangle)=1001,1300,1458,1820,3430\quad{\rm for}\quad J=0,2,4,6,8 .
\]
If the $5$ lengths are known to be in a given interval of size smaller than $2\pi\hbar/kt_0$, then they are determined by the $5$ numbers $y(t_0),y(2t_0),\ldots,y(5t_0)$.
\end{thm}

\begin{proof}
The first formula is the definition of $y$, and the numbers are squares of Clebsch-Gordan coefficients. We know $y(jt_0)$ for $j=-5,\ldots,5$, since $y(-t)=\overline{y(t)}$ and $y(0)=1$. Suppose that 2 choices of the lengths give the same numbers. The difference is a sum of at most 10 exponentials, which is $0$ for 10 consecutive values of $j$, so by the determinant of Vandermonde it is $0$. So both choices give the same frequencies, with the same total weights. All the 32 sums of different numbers from the list $1001,1300,1458,1820,3430$ are different, and so the weight of a frequency tells which $J$ contribute to it, even if some of the lengths are equal.
\end{proof}

So the 5 weights are the labels of the 5 channels. Of course each measurement has to be repeated many times, and the difficulties are in the phase of $y(t)$, in the gradients of the field, and in the excited states of the trap. If the 5 lengths are close to each other, then long times are necessary.

\begin{question}
What is the best way of measuring the $5$ lengths, with real errors?
\end{question}

A less precise answer may come from the internal state of a small cloud in a weak field. It says in which region the 5 lengths are, and it can be the first information that we get about them.

\end{document}